\documentclass[11pt,letterpaper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[left=1.08in,right=1.08in,top=.98in,bottom=1.02in]{geometry}
\usepackage{amsmath,amsthm,amssymb,mathtools,microtype}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={Bilinear exponential sums and nonlinear Roth theorems over finite fields},pdfauthor={Mark Lewko},bookmarksnumbered=true}
\allowdisplaybreaks[2]
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\numberwithin{equation}{section}
\newcommand{\F}{\mathbb F}

\newcommand{\E}{\mathbb E}
\newcommand{\Q}{\mathbb Q}
\newcommand{\one}{\mathbf 1}
\newcommand{\Tr}{\operatorname{Tr}}
\newcommand{\kb}{\overline k}
\newcommand{\urlref}[2]{\href{#1}{#2}}
\newcommand{\smhead}[1]{\par\medskip\noindent{\itshape #1.}\enspace}

\title{\vspace{-0.28in}Bilinear exponential sums and\\
nonlinear Roth theorems over finite fields}
\author{Mark Lewko}
\date{\vspace{-1.75em}}
\begin{document}
\maketitle
\begin{abstract}
Let $H\in\F_q[x,y]$ have degree $d$ less than the characteristic
and suppose that $H$ contains a term involving both variables.
For any nontrivial additive character $e$ we prove
\[
 \left|\sum_{x,y}a(x)b(y)e(H(x,y))\right|
 \le (d-1)\sqrt q
   \left(\sum_x|a(x)|^2\right)^{1/2}
   \left(\sum_y|b(y)|^2\right)^{1/2}.
\]
The constant $d-1$ is best possible. We use the argument to prove
a sharp $L^2$ estimate for bilinear averages along rational curves.
In particular, if $P,Q\in\F_q(t)$ and $1,P,Q$ are linearly
independent, every set $A\subset\F_q$ of size at least $Cq^{5/6}$
contains three distinct elements $x,x+P(t),x+Q(t)$. The same
density $Cq^{-1/6}$ suffices for nonlinear corners in $\F_q^2$.
Here $C$ and the required lower bound on the characteristic depend
only on the degrees of $P$ and $Q$.
\end{abstract}

\section{Introduction}

Let $k=\F_q$ have characteristic $p$ and let $e$ be a nontrivial
additive character of $k$. By Plancherel and Cauchy--Schwarz
\begin{equation}\label{pl}
 \left|\sum_{x,y\in k}a(x)b(y)e(xy)\right|
              \le\sqrt q\,\|a\|_{\ell^2}\|b\|_{\ell^2}
\end{equation}
where $\|a\|_{\ell^2}^2=\sum_x|a(x)|^2$. What happens if we
replace $xy$ by a polynomial $H(x,y)$? If $H=A(x)+B(y)$, taking
$a(x)=e(-A(x))$ and $b(y)=e(-B(y))$ makes each summand equal
to one. We prove the following converse, allowing rational functions.

We write $X\lesssim Y$ for $X\le CY$. Unless otherwise indicated,
$C$ and the required lower bound on $p$ depend only on the degrees
of the functions under consideration. We omit poles from sums.

\begin{theorem}\label{main}
Let $H\in k(x,y)$. If
\begin{equation}\label{der}
                  \frac{\partial^2 H}{\partial x\partial y}\ne 0
\end{equation}
as a rational function, then
\begin{equation}\label{mainineq}
 \left|\sum_{x,y}a(x)b(y)e(H(x,y))\right|
       \lesssim q^{1/2}\|a\|_{\ell^2}\|b\|_{\ell^2}.
\end{equation}
If the mixed derivative vanishes identically, the norm of this bilinear
form is comparable to $q$.
\end{theorem}

For a polynomial $H$ of degree $d<p$ this asks that some term
$cx^iy^j$ with $i,j\ge1$ occur. In this case we have the sharp bound
\begin{equation}\label{exact}
 \left|\sum_{x,y}a(x)b(y)e(H(x,y))\right|
              \le (d-1)\sqrt q\,\|a\|_{\ell^2}\|b\|_{\ell^2}.
\end{equation}

Equality occurs for $H(x,y)=(x+y)^d$ over suitable fields.
In applying \eqref{exact} we may first discard all terms depending
on just one variable, since we can absorb them into $a$ and $b$.

Taking $H(x,y)=P(x+y)$ and $a=b=1$ in \eqref{exact} gives the
usual Weil bound $(d-1)\sqrt q$ for the exponential sum associated
to a polynomial $P$ of degree $d\ge2$. For $xy$ the estimate reduces
to \eqref{pl}. For earlier estimates for general polynomials see
Gyarmati and S\'ark\"ozy \cite[Theorem 4]{GS} and Dong \cite{Dong}.

\smhead{Bilinear averages}
Our interest in this question arose in connection with the nonlinear
Roth problem. Here we use normalized counting measure, writing
$\|f\|_2^2=\E_x|f(x)|^2=q^{-1}\sum_x|f(x)|^2$.

\begin{theorem}\label{averaging}
Let $P,Q\in k(t)$ and suppose that $1,P,Q$ are linearly independent
over $k$. Then
\begin{equation}\label{ave}
 \left\|\frac1q\sum_t f(\,\cdot+P(t))g(\,\cdot+Q(t))
                -(\E f)(\E g)\right\|_2
        \lesssim q^{-1/4}\|f\|_2\|g\|_2 .
\end{equation}
The exponent $1/4$ is best possible over general finite fields.
\end{theorem}

For $P(t)=t$, $Q(t)=t^2$ we proved \eqref{ave} in
\cite[Theorem 1.2]{Lewko} in every odd characteristic. The proof
made use of a special property of the parabola. After evaluating
a Gauss sum, a change of variables allowed one to estimate the
resulting sum using multiplicative characters. Here we give an
argument which applies whenever the curve $(P(t),Q(t))$ is not
contained in a line.

\begin{corollary}\label{roth}
Let $P,Q\in\F_q(t)$ have degree at most $d$ and suppose that $1,P,Q$
are linearly independent over $\F_q$. If $p>p_0(d)$ and
$A\subset\F_q$ satisfies
\[
                              |A|\ge C_dq^{5/6},
\]
there are at least $|A|^3/(2q)$ pairs $(x,t)$ for which
\begin{equation}\label{progression}
                    x,\qquad x+P(t),\qquad x+Q(t)
\end{equation}
are three distinct elements of $A$.
\end{corollary}

\begin{proof}
Let $\delta=|A|/q$. Take $f=g=\one_A$ in \eqref{ave}, multiply the
difference by $\one_A$ and apply Cauchy--Schwarz. This gives
\begin{equation}\label{count}
 \frac1{q^2}\sum_{x,t}\one_A(x)\one_A(x+P(t))\one_A(x+Q(t))
                =\delta^3+O_d(q^{-1/4}\delta^{3/2}).
\end{equation}
There are $O_d(1)$ zeros of $PQ(P-Q)$, so repetitions contribute
$O_d(\delta/q)$. Both errors together are at most $\delta^3/2$
for $\delta\ge C_dq^{-1/6}$.
\end{proof}

In particular we obtain the exponent $5/6$ for all three of the pairs
\[
                 (t,t^{-1}),\qquad(t^2,t^2+t),\qquad(t^2,t^4).
\]
The last example asks for a quadratic progression in which the first
difference is a square. If $P(0)=Q(0)=0$ and both functions are
nonzero it suffices that neither be a constant multiple of the other.
In general the inclusion of $1$ in the hypothesis is important. For
instance $t^{-1}$ and $t^{-1}+1$ are linearly independent but the
last two elements of \eqref{progression} differ by one. We could
then take $A=\{0,2,\ldots,p-3\}$ in $\F_p$. We give a converse for
fixed rational functions over $\Q$ at the end of the paper.

For the parabola over prime fields, Bourgain and Chang \cite{BC}
obtained the exponent $14/15$. This was improved to $11/12$ by
Dong, Li and Sawin \cite{DLS}, to $7/8$ by Kavrut and Wu \cite{KW},
and to $5/6$ in \cite{Lewko}. For general polynomials see
\cite{Pel,DLS}. Hong and Lim \cite[Theorem 1.1]{HL} obtained
\eqref{ave} with a saving of $p^{-1/10}$ for fixed rational functions
over $\Q$ reduced modulo large primes.

The argument gives the same density bound for corners.

\begin{theorem}\label{corners}
Let $P,Q$ be as in Corollary~\ref{roth}. If $A\subset k^2$ has
density $\delta\ge C_d q^{-1/6}$, then for at least $\delta^3q^3/2$
triples $(x,y,t)$ the points
\begin{equation}\label{corner}
                 (x,y),\qquad (x+P(t),y),\qquad (x,y+Q(t))
\end{equation}
are distinct elements of $A$.
\end{theorem}

For polynomials of distinct degrees vanishing at zero, Han, Lacey
and Yang \cite{HLY} obtained the density bound $Cp^{-1/16}$ over
prime fields. Li, Shen, Truong and Wu \cite{LSTW} obtained
$Cp^{-1/14}$ for linearly independent polynomials vanishing at zero,
allowing equal degrees. For rational functions see Lim \cite{Lim}.

\smhead{The argument}
Two applications of Cauchy--Schwarz followed by the Weil bound
give \eqref{mainineq} with $q^{3/4}$ in place of $q^{1/2}$. In
\cite[Section 2]{Lewko} we discussed the possibility of iterating
this argument. The difficulty was that each step seemed to require
a new exponential sum estimate in a larger number of variables.

The main observation is that \emph{any} saving over the trivial
bound, valid over the finite extensions of $k$, suffices for the
entire iteration. At each step we have a sum of squares. A theorem
of Xu \cite{Xu} allows us to round down the exponent in the estimate
for this sum to the next integer. A result of Wan and Zhang \cite{WZ}
then gives the constant $d-1$. The use of arbitrarily high roots
was motivated by the short proof of Deligne's bound on Frobenius
eigenvalues due to Alp\"oge, as described in \cite{short}.

Squaring the Fourier expansion of the bilinear average leads to a
product of two translates of the Fourier transform of the curve.
Expanding this product in Section~\ref{shift} suggests the change
of variables
\[
                     s=P(x)-P(y),\qquad t=Q(x)-Q(y).
\]
For the parabola we can solve for $y=(t-s^2)/(2s)$ when $s\ne0$.
In general we only need to differentiate with respect to $s$ and
$t$, which can be done implicitly. In Section~\ref{averages} we
deduce both Roth theorems from a single estimate by taking the
Fourier transform in one variable at a time.

\medskip
\noindent\textit{Acknowledgments and AI usage.}
The results of this paper were obtained in the course of extensive
discussions with OpenAI's ChatGPT. ChatGPT also assisted in developing
the proofs and in writing the manuscript.

\newpage
\section{The bilinear estimate}\label{iteration}

Write $k_\nu$ for the extension of $k$ of degree $\nu$, put
$N=q^\nu$ and let $e_\nu(u)=e(\Tr_{k_\nu/k}u)$. We use two facts
about polynomial exponential sums. The first gives the exponent in
our estimate and the second gives the constant.

\begin{lemma}\label{round}
Let $F$ be a polynomial over $k$ and put
\[
             S_\nu(w)=\sum_{z\in k_\nu^l}e_\nu(F(w,z)),
                    \qquad w\in k_\nu^r.
\]
For any integer $a$,
\[
 \sum_w |S_\nu(w)|^2=o(N^{a+1})
       \quad\Longrightarrow\quad
 \sum_w |S_\nu(w)|^2=O(N^a).
\]
The constant may depend on $F$ and $k$.
\end{lemma}

\begin{proof}
This is the second moment case of Xu \cite[Theorem 3.5]{Xu}.
We include the reduction. By the trace formula $S_\nu$ is the
trace of the compactly supported direct image in $z$ of the
Artin--Schreier sheaf associated to $e(F)$. By constructibility
and Deligne's weight theorem \cite{DII}, we may partition the
parameter space into finitely many smooth locally closed sets on
which $S_\nu$ is a difference of sums of traces of pure lisse
sheaves of integral weights. On such a set of dimension $b$, Xu's
theorem with weight $a-b$ gives either $|S_\nu|\lesssim N^{(a-b)/2}$
everywhere on the set or
\[
            \limsup_{\nu\to\infty}N^{-a-1}
                        \sum_w|S_\nu(w)|^2>0.
\]
The second possibility is excluded. Summing the first bound squared
over $O(N^b)$ points proves the lemma.
\end{proof}

\begin{lemma}[Wan and Zhang]\label{degree}
If $F\in k[z_1,\ldots,z_n]$ has degree at most $d$, where $d\ge2$
and $p\nmid d$, then
\[
 \sum_{z\in k_\nu^n}e_\nu(F(z))=\sum_i c_i\alpha_i^\nu,\qquad
       \sum_i|c_i|\le 1+(d-1)+\cdots+(d-1)^n,
\]
where the integers $c_i$ and the complex numbers $\alpha_i$ are
independent of $\nu$.
\end{lemma}

This is \cite[Corollary 5.3.3]{WZ}, on taking the logarithmic
derivative of the $L$-function. In particular there is no
nonsingularity assumption on the leading form.

\begin{proposition}\label{principle}
Let $F(x,y,z)$ be a polynomial of degree at most $d$ as in
Lemma~\ref{degree}, with $z$ consisting of $l$ variables. Put
\[
           K_\nu(x,y)=N^{-r}\sum_{z\in k_\nu^l}e_\nu(F(x,y,z))
\]
where $r$ is an integer. Suppose that uniformly for
$\|a\|_{\ell^2}=\|b\|_{\ell^2}=1$ we have
\begin{equation}\label{saving}
               \left|\sum_{x,y}a(x)b(y)K_\nu(x,y)\right|=o(N)
               \qquad(\nu\longrightarrow\infty).
\end{equation}
Then for every $\nu\ge1$ we have
\begin{equation}\label{upgrade}
     \left|\sum_{x,y}a(x)b(y)K_\nu(x,y)\right|
            \le (d-1)^{l+1}\sqrt N\,\|a\|_{\ell^2}\|b\|_{\ell^2}.
\end{equation}
\end{proposition}

\begin{proof}
Write $K=K_\nu$. Starting with $H_0(x,t)=\one_{x=t}$, define
\begin{align*}
    H_{2j+1}(x,t)&=\sum_y K(x,y)H_{2j}(y,t),\\
    H_{2j+2}(x,t)&=\sum_y \overline{K(y,x)}H_{2j+1}(y,t).
\end{align*}
Thus $H_1=K$ and $H_2(x,t)=\sum_y\overline{K(y,x)}K(y,t)$.
Put $V_m=\sum_{x,t}|H_m(x,t)|^2$. We first show that for each
fixed $m$,
\begin{equation}\label{qual}
                              V_m=O_m(N^{m+1}).
\end{equation}
The constant may also depend on $F$ and $k$. Clearly $V_0=N$.
Suppose \eqref{qual} holds for $m$. By duality, applying \eqref{saving}
with $b(y)=H_m(y,t)$ gives
$\sum_x|H_{m+1}(x,t)|^2\le o(N^2)\sum_y|H_m(y,t)|^2$.
Here we use that \eqref{saving} also holds for $\overline{K(y,x)}$.
Summing in $t$ we obtain
\[
                       V_{m+1}\le o(N^2)V_m=o(N^{m+3}).
\]
For fixed $m$, $H_{m+1}$ is a polynomial exponential sum times
$N^{-(m+1)r}$. Thus Lemma~\ref{round}, after clearing this factor,
gives $V_{m+1}=O_m(N^{m+2})$. This proves \eqref{qual}.

To make the constant explicit, expand $V_m$ for $m\ge1$. We get
$N^{-2mr}$ times a single polynomial exponential sum of degree at
most $d$ in $n=2+2(m-1)+2ml=2m(l+1)$ variables. These are $x,t$,
the $m-1$ intermediate variables in each copy of $H_m$, and $l$
variables for each of the $2m$ factors. By Lemma~\ref{degree}, absorbing
$N^{-2mr}$ into the $\alpha_i^\nu$, we have
\[
               V_m=\sum_i c_i\alpha_i^\nu,\qquad
               \sum_i|c_i|\le(n+1)(d-1)^n .
\]
Combine equal terms and discard zero coefficients. By \eqref{qual}
each remaining $\alpha_i$ has absolute value at most $q^{m+1}$.
Indeed if the largest modulus were $R>q^{m+1}$, division by $R^\nu$
would give a sum of powers of distinct numbers of modulus one
tending to zero. The Ces\`aro mean of the square of its absolute
value tends to the sum of the squares of the coefficients. This is
a contradiction. Thus for all $m\ge1$ and all $\nu$,
\begin{equation}\label{quant}
                         V_m\le(n+1)(d-1)^n N^{m+1}.
\end{equation}

Finally, splitting the sum defining $H_{2m}$ at the middle variable
gives
\[
                  H_{2m}(s,t)=\sum_x\overline{H_m(x,s)}H_m(x,t).
\]
For $a,b$ of $\ell^2$ norm one, Cauchy--Schwarz gives
\[
 \left|\sum_{x,t}a(x)b(t)H_m(x,t)\right|^2
 \le\sum_x\left|\sum_t b(t)H_m(x,t)\right|^2
 =\sum_{s,t}\overline{b(s)}b(t)H_{2m}(s,t).
\]
Starting with $m=1$ and iterating, we get for each power of two $m$,
\[
              \left|\sum_{x,y}a(x)b(y)K(x,y)\right|^{2m}\le V_m,
\]
where we used Cauchy--Schwarz in both variables at the last step.
Take $2m$-th roots in \eqref{quant} and let $m$ tend to infinity
with $\nu$ fixed. Since $n/(2m)=l+1$, this gives \eqref{upgrade}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{main} and \eqref{exact}]
Let $K(x,y)=e_\nu(H(x,y))$, set equal to zero at poles. By two
applications of Cauchy--Schwarz, for weights of $\ell^2$ norm one,
\begin{equation}\label{cs}
 \left|\sum_{x,y}a(x)b(y)K(x,y)\right|^4
       \le\sum_{x,x'}\left|\sum_y K(x,y)\overline{K(x',y)}\right|^2 .
\end{equation}
If $H_{xy}\ne0$, then $H(x,y)-H(x',y)$ is nonconstant in $y$.
This remains true for all but $O(N)$ pairs $(x,x')$. Indeed, after
clearing denominators some coefficient in $y$ of the numerator of
$H_y(x,y)-H_y(x',y)$ is a nonzero polynomial in $x,x'$. By the
Weil bound the inner sum is $O(\sqrt N)$ for the remaining pairs,
since the phase has a pole of order less than $p$ on the projective
line. The right hand side is $O(N^3)$, proving \eqref{saving}.

For a polynomial of degree $d$ with a mixed term this proof works
for $p>d$. Taking $l=r=0$ in Proposition~\ref{principle} proves
\eqref{exact}. For $H=A/B$ we use the identity
\begin{equation}\label{inverse}
 K(x,y)=\frac1N\sum_{u,v}e_\nu\big(uA(x,y)+v(uB(x,y)-1)\big).
\end{equation}
Summing in $v$ forces $uB=1$. This gives \eqref{mainineq} by the
same proposition.

If $H_{xy}=0$, then $H_x$ is independent of $y$. Here we use the
fact that a rational function of bounded degree with zero derivative
in sufficiently large characteristic is constant, since it is a
rational function of the $p$-th power of the variable. Fix $b_0$
so that $H(x,b_0)$ is defined as a rational function. Applying the
same observation to $H(x,y)-H(x,b_0)$ in $x$ shows that
$H=A(x)+B(y)$. Cancelling the two phases gives $q^2+O(q)$ with
weights of absolute value one, proving the converse.
\end{proof}

\smhead{The constant in \eqref{exact}}
Fix $d\ge2$ and take a prime $p>d$ with $p\equiv-1\pmod d$.
There are arbitrarily large such primes by Dirichlet's theorem.
Work over $k=\F_{p^2}$ and take a nontrivial additive character $e$
trivial on $\F_p$. Since $k^*$ is cyclic and $d\mid p+1$, the
$d$-th powers in $k^*$ contain $\F_p^*$. They are therefore a union
of $(p+1)/d$ punctured lines over $\F_p$, one of which is $\F_p^*$. The sum of $e$ on this line is $p-1$ and on each other
punctured line it is $-1$. Hence
\[
                 \sum_{z\in k}e(z^d)
                    =1+d\left(p-\frac{p+1}d\right)=(d-1)p.
\]
Taking $H(x,y)=(x+y)^d$ and $a=b=1$ gives equality in \eqref{exact}.

\section{The exponential sum for the Roth problem}\label{shift}

Let $P,Q$ be as in Theorem~\ref{averaging}. Write
\[
                     K(u,v)=q^{-1/2}\sum_x e(uP(x)+vQ(x)).
\]
The estimate we will need is the following.

\begin{proposition}\label{shiftbound}
For each $(h,j)\ne(0,0)$,
\begin{equation}\label{shifted}
 \left|\sum_{u,v}a(u)b(v)K(u,v)\overline{K(u-h,v-j)}\right|
                 \lesssim\sqrt q\,\|a\|_{\ell^2}\|b\|_{\ell^2}.
\end{equation}
\end{proposition}

Expanding the two sums suggests the change of variables
\[
           s=P(x)-P(y),\qquad t=Q(x)-Q(y).
\]
Indeed, putting $a^*(s)=q^{-1/2}\sum_u a(u)e(us)$ and defining
$b^*$ similarly, the sum in \eqref{shifted} equals
\begin{equation}\label{changed}
                  \sum_{x,y}a^*(s)b^*(t)e(hP(y)+jQ(y)).
\end{equation}
For the parabola $P(x)=x$, $Q(x)=x^2$, each $(s,t)$ with $s\ne0$
determines $x,y$ uniquely. Since $y=(t-s^2)/(2s)$,
\[
          \frac{\partial^2}{\partial s\partial t}(hy+jy^2)
                         =-\frac{h}{2s^2}-\frac{jt}{s^3}\ne0.
\]
Thus Theorem~\ref{main} applies. The terms with $s=0$ give
$a^*(0)b^*(0)\sum_y e(hy+jy^2)$, which is also acceptable.
For other curves a difference may have several representations.
We show how to make the same argument without solving for $x,y$.

For two rational functions $S,T$ of $x,y$ put
$J(S,T)=S_xT_y-S_yT_x$. Where $J(S,T)\ne0$, differentiation in
$t=T$ with $s=S$ fixed is given by the usual chain rule
\[
                  H_t=\frac{J(S,H)}{J(S,T)},\qquad
                  H_{st}=\frac{J(H_t,T)}{J(S,T)} .
\]
These expressions are rational functions of $x,y$.

\begin{lemma}\label{changelemma}
Let $S,T,H$ be rational functions of $z=(x,y)$ such that
$J(S,T)$ and $H_{st}$ do not vanish identically. Let $U$ be the
open set where the functions are defined and both these expressions
are defined and nonzero. Then
\[
          \left|\sum_{z\in U(k)}a(S(z))b(T(z))e(H(z))\right|
                    \lesssim\sqrt q\,\|a\|_{\ell^2}\|b\|_{\ell^2}.
\]
We can further exclude the zeros of a bounded number of nonzero
polynomials of bounded degree.
\end{lemma}

\begin{proof}
Put $L=H_t$. On $U$ both maps
\[
                          (S,T),\qquad (L,T)
\]
have nonvanishing Jacobian. Thus any pair of values has $O(1)$
inverse images under either map. Indeed each solution is isolated
by the Jacobian condition and we can apply B\'ezout.

Over $k_\nu$ write
\[
 M(s,t)=\sum_{\substack{z\in U(k_\nu)\\ S(z)=s,\ T(z)=t}}e_\nu(H(z)).
\]
We will apply Proposition~\ref{principle} to $M$. To see that it
has the required form, introduce one variable $w$ with $wD(z)=1$,
where $D$ is the product of the denominators and the polynomials
required to be nonzero. On this set $S,T,H$ become polynomials in
$z,w$. Impose each of the three equations $wD=1$, $S=s$, $T=t$
by the identity $\one_{A=0}=N^{-1}\sum_u e_\nu(uA)$. The number
of variables and the degree are bounded.

As in \eqref{cs} it suffices to estimate
\[
                      C(s,s')=\sum_t M(s,t)\overline{M(s',t)}.
\]
This is a sum with phase $H(z)-H(z')$ over the curve
\begin{equation}\label{paircurve}
        S(z)=s,\qquad S(z')=s',\qquad T(z)=T(z'),\qquad z,z'\in U.
\end{equation}
The common value $t$ is a local parameter, since $J(S,T)$ is
nonzero at both points. In particular the curve is smooth wherever
nonempty. Along it we have
\[
       \frac{d}{dt}\big(H(z)-H(z')\big)=L(z)-L(z').
\]
The contribution of the pairs with $L(z)\ne L(z')$ is $O(\sqrt N)$
by the Weil bound on curves. For clarity, on every component meeting
this open set the phase is nonconstant. Its pole orders on the smooth
projective model are bounded in terms of the degrees and hence less
than $p$. The number and degrees of the components, their genera
and the number of missing points are bounded, by B\'ezout and the
genus bound for curves of bounded degree. We may thus apply
\cite[Theorem 5]{Bom} on each geometrically irreducible component
defined over $k_\nu$. The other components have no rational points
on the smooth open set.

Let $E(s,s')$ be the number of remaining pairs in \eqref{paircurve}.
For fixed $s$ there are $O(N)$ choices for $z$, since there are
$N$ choices for $T(z)$ and $O(1)$ inverse images under $(S,T)$.
For each $z$ there are only $O(1)$ choices for $z'$, since now
both $L(z')$ and $T(z')$ are prescribed. Thus
\[
          \sum_{s'}E(s,s')\lesssim N,\qquad
          \sum_{s,s'}|C(s,s')|^2
                  \lesssim N^3+\sum_s\left(\sum_{s'}E(s,s')\right)^2
                  \lesssim N^3 .
\]
This gives \eqref{saving} by \eqref{cs} and finishes the proof.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{shiftbound}]
In \eqref{changed} take
\[
 S=P(x)-P(y),\qquad T=Q(x)-Q(y),\qquad H=hP(y)+jQ(y).
\]
Interchanging $P,Q$ if necessary we may assume $h\ne0$. Put
\[
                         r(x)=\frac{Q'(x)}{P'(x)}.
\]
This function is nonconstant. Otherwise $Q-cP$ would have zero
derivative for some $c$, and consequently be constant. In particular
\[
              J(S,T)=P'(x)P'(y)(r(x)-r(y))\ne0,\qquad
              H_t=\frac{h+jr(y)}{r(x)-r(y)} .
\]
If $H_{st}=0$, differentiating the last expression gives
\[
 \frac{r'(x)}{P'(x)r(x)(h+jr(x))}
       =\frac{r'(y)}{P'(y)r(y)(h+jr(y))}.
\]
Since $x,y$ are independent, each side is constant. Thus the
nonconstant rational function $R=r/(h+jr)$ satisfies
\[
                               \frac{R'}R=cP'
\]
for some constant $c$. This is impossible. At a finite zero or
pole $a$ of $R$ over $\kb$, the coefficient of $(x-a)^{-1}$ in $R'/R$
is the signed order at $a$, which is nonzero since $p>\deg R$.
The derivative of a rational function has zero coefficient there.

Lemma~\ref{changelemma} now applies to \eqref{changed} off a
bounded number of curves of bounded degree. We explain why these
curves may be discarded. On a component where either $S$ or $T$
is nonconstant, each pair $(s,t)$ occurs $O(1)$ times by B\'ezout.
There are $O(q)$ points, so Cauchy--Schwarz bounds the contribution
by $O(\sqrt q\,\|a^*\|_{\ell^2}\|b^*\|_{\ell^2})$. On a component
where both are constant, $y$ must be nonconstant since $P$ has
finite level sets. Thus $hP(y)+jQ(y)$ is nonconstant and the sum
on the component is $O(\sqrt q)$ by the curve bound as before.
Components not defined over $k$ contribute only at intersections
with their conjugates. Intersections and isolated points account for
$O(1)$ terms. Plancherel gives $\|a^*\|_{\ell^2}=\|a\|_{\ell^2}$
and likewise for $b$, proving the proposition.
\end{proof}

\section{Bilinear averages and the nonlinear Roth problem}\label{averages}

We deduce both Theorem~\ref{averaging} and Theorem~\ref{corners}
from the following estimate. For functions $F,G$ on $k^2$ put
\[
            \mathcal A(F,G)(x,y)=\frac1q\sum_t
                         F(x+P(t),y)G(x,y+Q(t)).
\]

\begin{theorem}\label{mixavg}
Under the hypotheses of Theorem~\ref{averaging} we have
\begin{equation}\label{mixedavg}
\begin{split}
 &\left\|\mathcal A(F,G)(x,y)
       -\E_s F(s,y)\E_t G(x,t)\right\|_{L^2_{x,y}}\\
 &\hspace{12mm}\lesssim q^{-1/4}
       \left(\E_y\left(\E_x|F(x,y)|^2\right)^2\right)^{1/4}
       \left(\E_x\left(\E_y|G(x,y)|^2\right)^2\right)^{1/4}.
\end{split}
\end{equation}
\end{theorem}

Taking $F(x,y)=f(x+y)$ and $G(x,y)=g(x+y)$ gives \eqref{ave}
immediately. Indeed the two factors on the right are exactly
$\|f\|_2,\|g\|_2$ and the average in $x,y$ on the left is an
average in $x+y$. We will use the order of the averages on the
right a second time in counting corners.

\begin{proof}
Let $K$ be as in Section~\ref{shift}. Put $K_0(0,0)=0$ and
$K_0(u,v)=K(u,v)$ elsewhere. The Weil bound gives $|K_0|\lesssim1$,
since $uP+vQ$ is nonconstant for $(u,v)\ne(0,0)$. Also
\eqref{shifted} holds with $K_0$ in place of $K$. Indeed the two
products differ at only two points and the difference at either
point is $O(\sqrt q)$.

Take the Fourier transform of $F$ in the first variable and of $G$
in the second, writing
\[
    F_u(y)=\E_x F(x,y)e(-ux),\qquad G_v(x)=\E_y G(x,y)e(-vy).
\]
By Fourier inversion the nonzero frequencies in $\mathcal A(F,G)$
give
\[
                 q^{-1/2}\sum_{u,v} F_u(y)G_v(x)e(ux+vy)K_0(u,v).
\]
The zero frequency contributes $(1+O(1/q))F_0(y)G_0(x)$ since
we omit only $O(1)$ poles. The error has $L^2$ norm
$O(q^{-1}\|F\|_2\|G\|_2)$.

Squaring the absolute value of the displayed sum and averaging in
$x,y$, we write the second pair of frequencies as $(u-h,v-j)$.
This gives
\begin{equation}\label{square}
 \frac1q\sum_{h,j}\sum_{u,v}a_{h,j}(u)b_{h,j}(v)
                  K_0(u,v)\overline{K_0(u-h,v-j)}
\end{equation}
where
\[
    a_{h,j}(u)=\E_y F_u(y)\overline{F_{u-h}(y)}e(jy),\qquad
    b_{h,j}(v)=\E_x G_v(x)\overline{G_{v-j}(x)}e(hx).
\]
When $h=j=0$ the two functions are nonnegative and sum to
$\|F\|_2^2,\|G\|_2^2$, respectively. This term is therefore
$O(q^{-1}\|F\|_2^2\|G\|_2^2)$. For the remaining terms apply
Proposition~\ref{shiftbound} and then Cauchy--Schwarz in $h,j$.
The resulting bound is
\[
       \lesssim q^{-1/2}
       \left(\sum_{h,j,u}|a_{h,j}(u)|^2\right)^{1/2}
       \left(\sum_{h,j,v}|b_{h,j}(v)|^2\right)^{1/2}.
\]
By Plancherel in $j$ and then in $u$,
\begin{align*}
 \sum_{h,j,u}|a_{h,j}(u)|^2
   &=\E_y\sum_{h,u}|F_u(y)|^2|F_{u-h}(y)|^2\\
   &=\E_y\left(\sum_u|F_u(y)|^2\right)^2
     =\E_y\left(\E_x|F(x,y)|^2\right)^2 .
\end{align*}
The analogous identity holds for $b_{h,j}$. Taking square roots
proves \eqref{mixedavg}.
\end{proof}

\smhead{Sharpness of Theorem~\ref{averaging}}
Take $q=r^2$, $P(t)=t$, $Q(t)=t^2$ and $f=g=\one_{\F_r}$.
For each $x\in\F_r$ the average is at least $r/q$, whereas the
product of the means is $1/q$. Thus the left hand side of
\eqref{ave} is $\gtrsim q^{-3/4}$ while $\|f\|_2\|g\|_2=q^{-1/2}$.
This shows that $1/4$ is sharp in \eqref{ave}. It leaves open the
possibility of improving the exponent $5/6$ in Corollary~\ref{roth}.

\begin{proof}[Proof of Theorem~\ref{corners}]
Put
\[
     r(y)=\E_x\one_A(x,y),\qquad c(x)=\E_y\one_A(x,y),\qquad
     M=\E_{x,y}\one_A(x,y)r(y)c(x).
\]
Thus $M$ is the probability of obtaining a corner in $A$ if we
choose the initial point and the two increments independently
and uniformly. We claim that
\begin{equation}\label{precise}
 \frac1{q^3}\sum_{x,y,t}\one_A(x,y)\one_A(x+P(t),y)\one_A(x,y+Q(t))
                         =M+O(q^{-1/4}\sqrt M).
\end{equation}
If we substitute $F=G=\one_A$ in \eqref{mixedavg}, the bound depends
on the second moments of $r$ and $c$. To avoid this we take
\[
             F(x,y)=\frac{\one_A(x,y)}{\sqrt{r(y)}},\qquad
             G(x,y)=\frac{\one_A(x,y)}{\sqrt{c(x)}},
\]
interpreting quotients with zero denominator as zero. Both factors
on the right of \eqref{mixedavg} are now at most one. Since a horizontal
shift leaves $r(y)$ unchanged and a vertical shift leaves $c(x)$
unchanged, the resulting estimate is
\[
       \E_{x,y}\frac{|\mathcal A(\one_A,\one_A)(x,y)-r(y)c(x)|^2}
                           {r(y)c(x)}\lesssim q^{-1/2}.
\]
Multiplying the difference by $\one_A(x,y)$ and applying
Cauchy--Schwarz proves \eqref{precise}.

Finally H\"older's inequality gives
\[
     \delta^3\le\left(\E\one_A r c\right)
                 \left(\E\frac{\one_A}{r}\right)
                 \left(\E\frac{\one_A}{c}\right)\le M.
\]
The $O(1)$ zeros of $PQ$ contribute $O(\delta/q)$ to
\eqref{precise}. For $\delta\ge C_dq^{-1/6}$ we have
$q^{-1/4}\sqrt M\le C_d^{-3/2}M$. Taking $C_d$ sufficiently
large leaves at least $Mq^3/2$ triples of distinct points.
\end{proof}

\smhead{A converse}
For the inequality \eqref{ave} the hypothesis on $P,Q$ is clearly
necessary. If $uP+vQ$ is constant for some $(u,v)\ne(0,0)$, take
$f(x)=e(ux)$ and $g(x)=e(vx)$. The product of the means vanishes
and the average has absolute value $1+O(1/q)$.

For fixed $P,Q\in\Q(t)$ the same condition characterizes the
pairs for which one obtains any power saving in the density in
both Roth problems over all large prime fields. Indeed, after
clearing denominators, independence is witnessed by a nonzero
determinant of coefficients, which remains nonzero modulo all
large primes. Conversely we have the following.

\begin{proposition}\label{converse}
Suppose $1,P,Q$ are linearly dependent over $\Q$. For all sufficiently
large primes $p$ and all $q=p^m$ there are sets in $\F_q$ and $\F_q^2$,
each of density at least $q^{-C_{P,Q}/\sqrt{\log p}}$,
containing no triple \eqref{progression} of distinct elements and no
corner \eqref{corner} of distinct points, respectively.
\end{proposition}

\begin{proof}
If either function is zero we are done. Suppose first that $P\ne Q$.
Write $aP+bQ=c$ with $a,b,c$ fixed integers and $(a,b)\ne(0,0)$.
We will find $B\subset\F_q$ of the indicated density for which
every solution of
\begin{equation}\label{lin}
       a(v-u)+b(w-u)=c,\qquad u,v,w\in B
\end{equation}
satisfies $u=v=w$. Fix an $\F_p$-basis of $\F_q$ beginning with $1$.

If $c\ne0$, take $B$ to consist of those elements whose first coordinate, after
multiplication by $\lfloor p/2\rfloor/c$, belongs to
$[0,p/(4(|a|+|b|))]$. This set has density bounded below and
\eqref{lin} has no solution, as one sees in the first coordinate.

If $c=0$, the three coefficients are nonzero since $P,Q$
are nonzero and distinct. After relabeling and changing signs
\eqref{lin} becomes
\[
                        hv+lw=(h+l)u
\]
for fixed positive integers $h,l$. We recall Behrend's construction
\cite{Behrend}. Put $n=\lfloor\sqrt{\log p}\rfloor$,
$L=\lfloor p^{1/n}\rfloor$ and $D=\lfloor L/(h+l)\rfloor$.
Among the integers with $n$ base $L$ digits in $\{0,\ldots,D-1\}$,
choose a set $B_0$ on which the sum of the squares of the digits is
constant, of size at least
\[
                 \frac{D^n}{1+nD^2}\ge p\exp(-C\sqrt{\log p}).
\]
There are no carries on either side of the equation and both sides
are less than $L^n\le p$. The digit vector of $u$ is therefore a
convex combination of two vectors of the same length as itself.
This forces all three to be equal. Taking all elements of $\F_q$
with each coordinate in $B_0$ gives a set $B$ of density
$(|B_0|/p)^m\ge q^{-C/\sqrt{\log p}}$.

Now $B$ contains no triple of distinct elements as in
\eqref{progression}, and $\{(x,y):x+y\in B\}$ contains no corner
of distinct points by \eqref{lin}. If $P=Q$, the first conclusion
is immediate. For the second apply the preceding argument to
$P,2Q$ and take $\{(x,y):x+2y\in B\}$.
\end{proof}

\end{document}